\documentclass[11pt,reqno]{amsart}

\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{microtype}
\usepackage[a4paper,margin=28mm,top=27mm,bottom=29mm,headheight=15pt,headsep=8mm]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{booktabs,tabularx,array}
\usepackage{xcolor}
\usepackage[bookmarksnumbered=true]{hyperref}
\definecolor{linkblue}{RGB}{25,65,120}
\hypersetup{
  colorlinks=true,
  linkcolor=linkblue,
  citecolor=linkblue,
  urlcolor=linkblue,
  pdftitle={Equivariant Embeddings, Homomorphism Rigidity, and Real Forms of Monstrous Lie
Algebras},
  pdfauthor={Dingsheng Hu}
}

\numberwithin{equation}{section}
\allowdisplaybreaks[2]

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{example}[theorem]{Example}

\theoremstyle{remark}

\newcommand{\Tr}{\operatorname{Tr}}
\newcommand{\End}{\operatorname{End}}
\newcommand{\Aut}{\operatorname{Aut}}
\newcommand{\ad}{\operatorname{ad}}
\newcommand{\id}{\operatorname{id}}
\newcommand{\ord}{\operatorname{ord}}
\newcommand{\lcm}{\operatorname{lcm}}
\newcommand{\gr}{\operatorname{gr}}
\newcommand{\Vir}{\mathrm{Vir}}
\newcommand{\M}{\mathbb{M}}
\newcommand{\B}{\mathbb{B}}
\newcommand{\C}{\mathbb{C}}
\newcommand{\R}{\mathbb{R}}
\newcommand{\Z}{\mathbb{Z}}

\title[Embeddings of Monstrous Lie Algebras]{Equivariant Embeddings, Homomorphism Rigidity,
and Real Forms of Monstrous Lie Algebras}

\author{Dingsheng Hu}
\address{School of Mathematics and Statistics, Wuhan University, Wuhan 430072, China}
\email{hudingsheng618@gmail.com}


\date{December 22, 2026}
\begin{document}

\begin{abstract}
We study embeddings of Carnahan's monstrous Lie algebras $M_g$ into
the Monster Lie algebra $M$. For Fricke $g$, normalizing the centralizer
action to fix the real simple root line gives a bigraded
$C_{\M}(g)$-equivariant embedding, proper for $g\ne1$. The key step is
an injection from each relevant twisted weight space into a single
untwisted weight space. We construct it using two modes in a vertex
algebra of central charge $26$ and a decomposition into Virasoro
modules. For non-Fricke $g$, every complex Lie algebra homomorphism
$M_g\to M$ vanishes, even without a grading condition. Among Fricke
classes, the normalized action admits a split real form precisely for
$1A$ and $2A$. In particular, the $2A$ embedding can be defined over
$\R$ with the action of $2\cdot\B$. All Fricke classes admit an
equivariant embedding for real forms defined by antilinear Chevalley
involutions.
\end{abstract}

\maketitle

\section{Introduction}
Borcherds asked whether the Baby Monster Lie algebra embeds in the
Monster Lie algebra compatibly with the double cover of the Baby Monster,
and posed the analogous question for the other monstrous Lie algebras
\cite[\S15, Problem~(5)]{Bor92}. Two features of the question matter
here. An inclusion of graded vector spaces need not respect brackets,
and even a Lie algebra embedding need not respect a specified group
action. Carbone \cite[\S7.2, Questions~4 and~5]{Carb26} also asks about
proper embeddings for Fricke classes and about the relation to the
fixed algebra $M^g$.

We work with the Moonshine vertex operator algebra $V^\natural$
of Frenkel, Lepowsky and Meurman \cite{FLM88}, the Monster
$\M=\Aut(V^\natural)$ and the Monster Lie algebra $M$ of
Borcherds \cite{Bor92}. For $g\in\M$ set $H=C_{\M}(g)$.
Throughout, $M_g$ denotes Carnahan's quantized Lie algebra
\cite{Car16,Car18} with its two-dimensional Cartan subalgebra.
We use algebraic direct sums of root spaces, over $\C$ unless specified.
The signed multiplicities of \cite[\S10]{Bor92} also define a family
of Lie superalgebras. Section~\ref{sec:nonfricke} treats those separately.

For $g\in 2A$ we have $H\simeq2\cdot\B$, where $\B$ is the Baby
Monster \cite{DLM96}. Our source is the rank-two algebra attached to
$2A$. The fake Baby Monster Lie algebra of \cite[\S14]{Bor92}
has rank $18$. On the twisted module we use the action implementing
$H$ on vertex operators and fixing the ground line pointwise.
Section~\ref{sec:setup} constructs this action and specifies the
normalization of the form and grading.

\begin{theorem}[Complex embeddings and vanishing]\label{thm:main_dichotomy}
Let $g\in\M$ and $H=C_{\M}(g)$.
\begin{enumerate}
\item If $g$ is Fricke, there is a bigrading-preserving,
$H$-equivariant Lie algebra embedding $\iota:M_g\hookrightarrow M$
for the normalized action $\rho'$ of~\eqref{eq:norm_action}.
It preserves the normalized invariant forms, and its image is proper
if $g\ne1$.
\item If $g$ is non-Fricke, every complex Lie algebra homomorphism
$M_g\to M$ is zero, with no hypothesis on the grading or group action.
\item For non-Fricke $g$, every complex-linear bracket-preserving map
from any of the rank-two superalgebras specified in
Section~\ref{sec:super} to the ordinary Lie algebra $M$ is zero.
\end{enumerate}
\end{theorem}

To explain the Fricke construction, write $r=\ord(g)$ and let $N$ be
the level of the McKay--Thompson series $T_g$. The two integers can
differ. After relabelling momenta by $(a,b/N)\mapsto(a,b)$, the
essential representation-theoretic assertion is
\[
 V^\natural(g)_{1+n/N}\ \hookrightarrow\
 V^\natural_{1+n}\qquad(n\ge1)
\]
as $H$-modules. Subscripts denote conformal weights. We obtain an
injection into a sum of low weights by applying a single mode to a
state in Carnahan's vertex algebra of central charge $26$.
The oscillator expansion uses only one vector at each oscillator
degree. An orthogonality argument separates the vacuum Virasoro module,
and a map on partitions puts the low weights into weight $1+n$.
Lemma~\ref{lem:embedding} then extends the resulting injections
through the Borcherds--Kac--Moody (BKM) presentation.

The non-Fricke argument compares commuting subspaces. Jurisich's free
Lie algebra decomposition \cite{Jur98} implies that an abelian
subalgebra of $M$ has dimension at most three. In $M_g$ a single
period of the positive isotropic ray contributes $24$ commuting
vectors \cite{Car18}. The resulting kernel contains the Cartan
subalgebra, even for a homomorphism that mixes degrees.

\begin{theorem}[Real forms]\label{thm:main_real}
Suppose $g$ is Fricke.
\begin{enumerate}
\item A bigrading-preserving split real form of $M_g$ compatible with
$\rho'(H)$ exists exactly for $1A$ and $2A$. For $r>2$ the obstruction
holds for every action implementing $H$ on the twisted module in the
sense of Theorem~\ref{thm:split_class}.
\item For $2A$ one can choose a split real source and a
$2\cdot\B$-equivariant isometric embedding
$M_{2A,\R}\hookrightarrow M_\R$ into the split real Monster Lie algebra.
\item For every Fricke $g$, both algebras admit $H$-invariant
antilinear Chevalley involutions of compact type. For any such pair
the embedding in Theorem~\ref{thm:main_dichotomy}(1) can be chosen to
intertwine them. On fixed real forms its image is the fixed algebra
of an automorphism commuting with $H$.
\end{enumerate}
\end{theorem}

The automorphism in the last statement is constructed from the
complements of the embedded simple root spaces. When $g\ne1$,
the image cannot be contained in $M^g$. Indeed, $g$ acts on the
first column of $M_g$ with exact order $r$ by
Lemma~\ref{lem:order_lattice}. For example, in class $2A$ it acts
as $-1$ on the $96256$-dimensional space $(M_{2A})_{1,2}$
\cite[eqs.~(6.1)--(6.2)]{PPV16}.

\section{Root spaces and the centralizer action}\label{sec:setup}
\subsection{The grading and invariant form}
Write $q=e^{2\pi i\tau}$ and
\[
 T_g(\tau)=\Tr_{V^\natural}\bigl(gq^{L_0-1}\bigr)
 =q^{-1}+\sum_{m\ge1}c_g(m)q^m,\qquad
 c_g(m)=\Tr(g\mid V^\natural_{m+1}).
\]
Here $V^\natural_0=\C\mathbf1$, $V^\natural_1=0$ and
$\dim V^\natural_2=196884$. We set $c_g(-1)=1$, $c_g(m)=0$ for
$m<-1$ and $c(m)=c_1(m)$. In particular $T_1=J=j-744$.
Let $N=r\ell_0$ be the level of $T_g$, with $r=\ord(g)$ and
$\ell_0\in\Z_{\ge1}$ \cite{CN79,Bor92,Car16}.
The Fricke condition is $T_g(-1/\tau)=T_g(\tau/N)$.
For non-Fricke $g$ the series is regular at the cusp $0$.

We recall the part of Carnahan's construction used here. A bar on
an integer denotes reduction modulo $N$. The unrolled abelian
intertwining algebra $W={}^{g}_{N}V^\natural$ has components
\begin{equation}\label{eq:unroll}
 W_{\bar a,\bar b}
 =\{v\in V^\natural(g^a):\widetilde g v=e^{2\pi i b/N}v\}.
\end{equation}
The lift $\widetilde g$ acts by $e^{2\pi iL_0}$ on $V^\natural(g)$
and by $g$ on $V^\natural$ in row $\bar0$. We follow the convention
of \cite[Theorem~2.5.4]{Car16}. When $N>r$, the row index is part
of the data even if two rows are copies of the same twisted module.
For the quantized algebra, \cite[Proposition~3.2.6]{Car16} gives
\begin{equation}\label{eq:ng}
 (M_g)_{a,b}\ \cong\
 (W_{\bar a,\bar b})_{1+ab/N}\quad ((a,b)\ne(0,0)).
\end{equation}
On the left the integer label $(a,b)$ represents momentum $(a,b/N)$.
The isomorphism respects the lifted centralizer action. Degree zero
is the two-dimensional Heisenberg Cartan subalgebra $\mathfrak h$.

From here through Section~\ref{sec:fricke_proof} assume $g$ is
Fricke. The graded dimension in row $\bar1$ is
\begin{equation}\label{eq:graded_dim}
 \Tr_{V^\natural(g)}q^{L_0-1}=T_g(-1/\tau)=T_g(\tau/N),
 \qquad \dim V^\natural(g)_{1+m/N}=c_g(m).
\end{equation}
For the first equality sum the component characters in
\cite[Definition~2.3.5 and Theorem~2.5.4]{Car16} over $\bar b$.
Fourier inversion gives $\sum_{\bar b} F^g_{1,b}=\widehat F^g_{1,0}$,
and the latter is $T_g|_0 S$ for
$S=\left(\begin{smallmatrix}0&-1\\1&0\end{smallmatrix}\right)$.
This fixes the leading scalar as well as the exponent. In particular the ground line has
weight $\Delta=1-1/N$ and $c_g(0)=0$.

By \cite[Lemma~4.1 and Theorem~4.2]{Car12} and
\cite[Propositions~3.4.3 and~4.1.1]{Car16}, the underlying graded
algebra is the rank-two centerless BKM algebra with one real simple
root $(1,-1)$ and imaginary simple roots $(1,m)$ of multiplicity
$c_g(m)>0$ for $m\ge1$. Thus the entire first column consists of
simple root spaces. In particular~\eqref{eq:ng} gives
\begin{equation}\label{eq:root_id}
 (M_g)_{1,m}\cong V^\natural(g)_{1+m/N},
 \qquad M_{1,m}\cong V^\natural_{1+m}.
\end{equation}
Here and below an absent space is zero. We identify $M_1$ with $M$
using the Monster-equivariant first column and the BKM presentation
\cite[\S\S6--7]{Bor92}.

Let $B_g$ be the invariant form with sign and scale chosen to agree
on the Cartan subalgebra with the momentum pairing. The induced
pairing on root labels and our normalized algebra form are
\[
 \langle (a,b),(c,d)\rangle_N=-\frac{ad+bc}{N},
 \qquad B_g^{\rm norm}=N^{-1}B_g.
\]
Scaling the form on $\mathfrak h$ by $N^{-1}$ scales the dual form
by $N$. The normalized root pairing is therefore
$\langle(a,b),(c,d)\rangle=-(ad+bc)$ on $II_{1,1}=\Z^2$.
Identify the Cartan subalgebras by the map dual to the inverse
relabelling of roots. It preserves root evaluations and the normalized
forms. Thus an isometry in this paper satisfies
\begin{equation}\label{eq:scale}
 B_1(\iota x,\iota y)=N^{-1}B_g(x,y).
\end{equation}
We write $(\cdot,\cdot)$ for the normalized Lie algebra forms.
\subsection{The normalized centralizer action and the actual root lattice}

By~\cite[Propositions~2.5.2 and~3.2.6, Theorem~2.5.4]{Car16}, there is a finite
central extension
\[
1\longrightarrow K\longrightarrow\widehat H\longrightarrow H
\longrightarrow1,\qquad K\cong\mu_r,
\]
acting on the abelian intertwining algebra, its unrolling, the conformal
vertex algebra obtained by adding a torus, and the quantized Lie algebra.
The order $r$ determines the kernel. The level $N$ determines
the unrolled bigrading. The distinguished lift $\widetilde g$ restricts to
$e^{2\pi i L_0}$ on $V^\natural(g)$, and hence acts on
$(M_g)_{1,m}$ by $e^{2\pi i m/N}$. The kernel acts by a character on
the $g$-twisted module, and by its $a$-th power on the $g^a$-twisted
module. Indeed, the scalar actions multiply under the nonzero intertwining
products between successive twisted sectors. These statements remain
valid after unrolling and adding a torus.

Write $\rho$ for the lifted action. Let $\chi : \widehat{H} \to \C^\times$ be the character
afforded by the one-dimensional real simple root space $(M_g)_{1,-1} \cong
V^\natural(g)_{1-1/N}$. For $t \in \C^\times$, let $D_t \in \Aut(M_g)$ act as $t^a \id$ on
$(M_g)_{a,b}$. Define the \emph{normalized centralizer action} by
\begin{equation}\label{eq:norm_action}
\rho'(\widehat{h}) := D_{\chi(\widehat{h})^{-1}} \circ \rho(\widehat{h}) \qquad (\widehat{h}
\in \widehat{H}).
\end{equation}
Since the action of $\widehat H$ preserves the grading, it commutes with
every $D_t$. The lifted action preserves the form and fixes
the Heisenberg Cartan subalgebra. Each $D_t$ has the same two
properties since the form pairs only opposite degrees. Hence $\rho'$ is a group
homomorphism. Each $k\in K$ acts in degree $(a,b)$ by $\chi(k)^a$, so $\rho'$ is
trivial on $K$. The resulting action is independent of the choice of
lift of an element of $H$. On the real simple root space it is trivial
by definition, and on the opposite real simple root space it is trivial
by invariance and nondegeneracy of the pairing. Its restriction to
$V^\natural(g)$ is the unique lift of each $h\in H$ implementing $h$
on the twisted vertex operators and fixing the one-dimensional lowest
weight space pointwise. Uniqueness follows from Schur's lemma.

On $V^\natural(g) = \bigoplus_{c_g(m)>0} (M_g)_{1,m}$, the normalized action of $g \in H$ is
\begin{equation}\label{eq:U_def}
U := \rho'(g)\big|_{V^\natural(g)} =
\chi(\widetilde{g})^{-1}\rho(\widetilde{g})\big|_{V^\natural(g)} = e^{2\pi i(L_0 + 1/N)},
\end{equation}
which acts on each nonzero positive simple root space $(M_g)_{1,m}$ by
\begin{equation}\label{eq:norm_g}
U\big|_{(M_g)_{1,m}} = e^{2\pi i(m+1)/N}\id \qquad \bigl(m = -1 \text{ or } m \ge 1,\;
c_g(m) > 0\bigr).
\end{equation}

\begin{lemma}[Exact order of $U$ and actual root lattice]\label{lem:order_lattice}
Let $g \in \M$ be a Fricke element of order $r = \ord(g) \ge 2$, let $N$ be the level of
$T_g$, and set $\ell_0 := N/r$. The following statements hold.
\begin{enumerate}
\item The operator $U = \rho'(g)|_{V^\natural(g)}$ of~\eqref{eq:U_def} has exact order
$\ord(U) = r$.
\item $\gcd\{m + 1 : m \ge 1,\; c_g(m) > 0\} = \ell_0 = N/r$.
\item Inside the ambient grading lattice $II_{1,1} = \Z^2$, the actual root lattice $Q_g$
generated by the roots of $M_g$ is
\[
Q_g = \Z(1,-1) \oplus \Z(0,\ell_0) = \bigl\{(a,b) \in \Z^2 : a + b \equiv 0 \pmod{\ell_0}\bigr\},
\]
which has index $\ell_0$ in $II_{1,1}$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) Since $\rho'$ is a linear action of $H$ and $g^r = 1$, we have $U^r =
\id_{V^\natural(g)}$, so $\ord(U) \mid r$. Conversely, because $U$ differs from
$\rho(\widetilde{g})$ on $V^\natural(g)$ by a nonzero scalar, $U^k Y_{V^\natural(g)}(u,z)
U^{-k} = Y_{V^\natural(g)}(g^k u, z)$ for all $u \in V^\natural$ and $k \in \Z$. If $U^k$ is
a scalar, then $I := \{v \in V^\natural : Y_{V^\natural(g)}(v,z) = 0\}$ contains $g^k u - u$
for all $u \in V^\natural$. The kernel $I$ is an ideal. Indeed, for a $g$-eigenvector $u$ and
$v\in I$, twisted weak associativity gives
$Y_{V^\natural(g)}(Y(u,z_0)v,z_2)=0$ after cancellation of the
common invertible formal power of $z_2+z_0$. Taking coefficients and
using linearity shows that $u_jv\in I$ for all $j$.
The vacuum acts as the identity, so simplicity gives $I=0$. Hence $g^k = 1$ in $\M =
\Aut(V^\natural)$ and $r \mid k$. This proves $\ord(U)=r$.

(2) Let $d := \gcd\{m+1 : m \ge 1,\; c_g(m) > 0\}$, and let $e_1 \in V^\natural(g)_{1-1/N}$
be nonzero. Since $L_1 e_1 = 0$ and $N \ge 2$,
\[
L_1 L_{-1} e_1 = [L_1, L_{-1}] e_1 = 2 L_0 e_1 = 2\!\left(1 - \frac{1}{N}\right) e_1 \neq 0,
\]
so $L_{-1} e_1 \in V^\natural(g)_{2-1/N} = (M_g)_{1, N-1}$ is nonzero. Thus $c_g(N-1) > 0$,
whence $d \mid N$. By~\eqref{eq:norm_g},
\[
r = \ord(U) = \lcm_{c_g(m) > 0}\!\left(\frac{N}{\gcd(N, m+1)}\right) = \frac{N}{\gcd(N, d)}
= \frac{N}{d},
\]
so $d = N/r = \ell_0$.

(3) The positive simple roots of $M_g$ in $II_{1,1}$ are $(1,-1)$ and $(1,m)$ for $m \ge 1$
with $c_g(m) > 0$. Since $(1,m) - (1,-1) = (0, m+1)$, part~(2) gives $Q_g = \Z(1,-1) \oplus
\Z(0,\ell_0) = \{(a,b) \in \Z^2 : a+b \equiv 0 \pmod{\ell_0}\}$, of index $\ell_0$ in $\Z^2$.
\end{proof}

For $g=1$ the normalized action is the original Monster action and
$Q_1=II_{1,1}$, since $c(1)$ and $c(2)$ are both positive.

\subsection{From simple root spaces to Lie algebras}
The following argument uses only the rank-two presentation
\cite{Bor88,Bor92,Car12}. The real case uses its split version.

\begin{lemma}[Extension criterion]\label{lem:embedding}
Let $\mathfrak g,\mathfrak m$ be centerless BKM algebras over
$\mathbb F=\R$ or $\C$ with the common Cartan realization and
normalized forms above. Suppose their positive simple roots are
$\alpha_{-1}=(1,-1)$ of multiplicity one and $\alpha_n=(1,n)$ for
$n$ in $S_{\mathfrak g}\subseteq S_{\mathfrak m}\subseteq\Z_{\ge1}$,
respectively, with finite multiplicities. Assume a finite group $H$
acts by graded isometries fixing the Cartan subalgebra pointwise.
Every family of $H$-equivariant injections
\[
 \iota_n:\mathfrak g_{1,n}\hookrightarrow\mathfrak m_{1,n}
 \qquad(n\in\{-1\}\cup S_{\mathfrak g})
\]
extends to an $H$-equivariant graded isometric Lie algebra embedding
fixing $\mathfrak h$ pointwise.

Suppose further that both algebras have $H$-commuting Chevalley
involutions $\omega_{\mathfrak g},\omega_{\mathfrak m}$, both linear
or both antilinear, acting by $-1$ on the real Cartan subspace.
If the injections preserve $\langle x,y\rangle_\omega=-(x,\omega y)$,
the extension can be chosen to intertwine the involutions.
\end{lemma}

\begin{proof}
For each $n$ choose an $H$-equivariant left inverse of $\iota_n$ by
averaging. Its transpose under the perfect opposite-root pairings
defines an injection $\iota_n^*$ on the negative simple root space
such that
\begin{equation}\label{eq:pairing}
  (\iota_n x,\iota_n^*y)_{\mathfrak m}=(x,y)_{\mathfrak g}.
\end{equation}
In the case with involutions take instead
$\iota_n^*=\omega_{\mathfrak m}\iota_n\omega_{\mathfrak g}^{-1}$.
This map is linear and satisfies~\eqref{eq:pairing} by the assumed
isometry, as one sees on writing $y=\omega_{\mathfrak g}z$.

Use these maps on the generators and the identity on $\mathfrak h$.
The Cartan relations hold because root evaluations agree. For dual
bases $e_{n,k},f_{n,k}$ the opposite brackets must be
\[
 [e_{n,k},f_{m,j}]=\delta_{nm}\delta_{kj}h_{\alpha_n},
 \qquad (h_\alpha,h)=\alpha(h).
\]
For equal indices $n=m$ this follows in the target from invariance
and~\eqref{eq:pairing}. For $n\ne m$ the target degree $(0,n-m)$
vanishes by the triangular decomposition. All linear relations among
the $h_{\alpha_n}$ are preserved. Finally,
\[
 \langle\alpha_{-1},\alpha_{-1}\rangle=2,\quad
 \langle\alpha_{-1},\alpha_n\rangle=1-n,\quad
 \langle\alpha_n,\alpha_m\rangle=-(n+m)\quad(n,m\ge1).
\]
Thus $(\ad e_{-1})^ne_{n,k}=0$ and its negative counterpart hold
on the full corresponding target spaces, including $n=1$. There are
no orthogonal pairs of imaginary simple roots. This verifies the
presentation and gives a graded homomorphism $\iota$. Equivariance
and the asserted compatibility can be checked on the generators.

The pulled-back form agrees with the source form on the Cartan
subalgebra. Both forms pair only opposite degrees. For $x,y$ of
opposite nonzero degrees $\alpha,-\alpha$, choose $h$ with
$\alpha(h)\ne0$. Since $[x,y]\in\mathfrak h$,
\[
 (\iota x,\iota y)_{\mathfrak m}
 =\frac{(\iota[x,y],\iota h)_{\mathfrak m}}{\alpha(h)}
 =\frac{([x,y],h)_{\mathfrak g}}{\alpha(h)}
 =(x,y)_{\mathfrak g}.
\]
Nondegeneracy of the source form implies injectivity.
\end{proof}

\section{The Fricke embedding}\label{sec:fricke_proof}

Throughout this section, fix a nontrivial Fricke element $g \in \M$ of order $r \ge 2$ and
level $N \ge 2$, with centralizer $H = C_{\M}(g)$. By Lemma~\ref{lem:embedding}
and~\eqref{eq:root_id}, proving Theorem~\ref{thm:main_dichotomy}(1) reduces to constructing
an $H$-equivariant linear injection $\iota_n : V^\natural(g)_{1+n/N} \hookrightarrow
V^\natural_{1+n}$ for every integer $n \ge 1$ with $c_g(n) > 0$.

\subsection{A family of invariant triples}

Let $L=\Z u\oplus\frac1N\Z v$ be the momentum grading group with
$(u,u)=(v,v)=0$ and $(u,v)=-1$. Its pairing is not integral in general.
We therefore use Carnahan's add-a-torus construction rather than an
ordinary lattice vertex algebra attached to $L$.

Recall $W$ from~\eqref{eq:unroll}. Its grading has quadratic form
$e^{2\pi i ab/N}$. Let $\mathfrak h_L=L\otimes_{\Z}\C$ and let $M(1)$ denote the
rank-two Heisenberg oscillator space. Put
$\pi_\gamma=M(1)\otimes\C e^\gamma$ for $\gamma\in L$.
Carnahan's graded tensor product with the lattice abelian intertwining
algebra of inverse quadratic form gives the conformal vertex algebra
\[
A=AT_{II_{1,1}(N)}(W),\qquad
A_{(a,b/N)}=W_{\bar a,\bar b}\otimes\pi_{(a,b/N)}.
\]
Here the two abelian $3$-cocycles are made inverse by the choice of
an abelian coboundary, as in~\cite[Definition~2.4.1,
Proposition~2.4.3 and Corollary~2.4.5]{Car16}. The graded tensor product
is consequently an ordinary conformal vertex algebra of central
charge $26$. Matching discriminant classes specifies the summands.
The vertex operators on homogeneous tensors are tensor products
of the internal and lattice intertwining operators, up to nonzero scalars.

The action of $\widehat H$ from \cite[Theorem~2.5.4]{Car16} is homogeneous,
acts trivially on the Heisenberg factor, and preserves both conformal
vectors. Multiplication by $t^a$ on $A_{(a,b/N)}$ is a conformal vertex
algebra automorphism, because all products add the first coordinate.
Consequently the normalization of~\eqref{eq:norm_action} applies to
$A$ as well, and gives an action of $H$ commuting with the internal and
Heisenberg Virasoro operators. On $A_{(1,n/N)}$ the lowest-oscillator
embedding of $V^\natural(g)_{1+n/N}$ is well-defined, since the
specified $L_0$-eigenvalue forces the distinguished-lift eigenvalue
$e^{2\pi i n/N}$. The form of~\cite[Proposition~3.1.8]{Car16} is
invariant, and pairs opposite homogeneous summands through the
contragredient pairings of their internal and Heisenberg factors.
Denote this form on $A$ by $(\cdot,\cdot)_A$, with
$(\mathbf1,\mathbf1)_A=1$.

Set $\gamma_0=(1,-1/N)$, of squared norm $2/N$. At momentum
$\gamma_0$ the weight-one space is the ground line tensored with
$e^{\gamma_0}$. The opposite weight-one space is its dual, by the
nondegenerate pairing on $A$ and the contragredience of the opposite
twisted modules. The normalized $H$-action fixes each line pointwise.
Choose ground vectors $e_1$ and $f_{-1}$ of internal weight $1-1/N$
in $W_{\bar1,\overline{-1}}$ and $W_{\overline{-1},\bar1}$,
respectively. Put
\begin{equation}\label{eq:EF_def}
 E=\sqrt N\,e_1\otimes e^{\gamma_0},\qquad
 F=\sqrt N\,f_{-1}\otimes e^{-\gamma_0}.
\end{equation}
Both are primary for the total Virasoro action. Their factors are
highest-weight vectors and their weights add to
$(1-1/N)+(\gamma_0,\gamma_0)/2=1$.

Use the convention $Y_A(v,z)=\sum_{j\in\Z}v_{(j)}z^{-j-1}$.
For any primary $v$ of weight one the invariant form identity
\cite{FHL93,Car16} specializes to
\begin{equation}\label{eq:wt1_adj}
 (Y_A(v,z)w_1,w_2)_A=-(w_1,z^{-2}Y_A(v,z^{-1})w_2)_A,
 \qquad v_{(j)}^*=-v_{(-j)} .
\end{equation}
The sign comes from $(-z^{-2})^{L_0^{\rm tot}}v=-z^{-2}v$.
Since $E_{(1)}F$ has weight and momentum zero, it is a multiple
of the vacuum. Its coefficient is
$(E_{(1)}F,\mathbf1)_A=-(F,E)_A\ne0$ by~\eqref{eq:wt1_adj}.
Rescale $f_{-1}$ so that $E_{(1)}F=N\mathbf1$.

\begin{lemma}[$H$-invariant $\mathfrak{sl}_2$-triples in $A$]\label{lem:sl2}
Set $h_0 := N\, \mathbf{1} \otimes \gamma_0(-1)\mathbf{1} \in A_{(0,0)}$. For every integer
$\ell \ge 1$, the operators
\[
E_\ell := E_{(\ell)}, \qquad F_{-\ell} := F_{(-\ell)}, \qquad H_\ell := (h_0)_{(0)} + N\ell\,\id
\]
commute with the normalized $H$-action $\rho'$ on $A$ and form an $\mathfrak{sl}_2$-triple.
\[
[H_\ell, E_\ell] = 2 E_\ell, \qquad [H_\ell, F_{-\ell}] = -2 F_{-\ell}, \qquad [E_\ell,
F_{-\ell}] = H_\ell.
\]
Moreover, $(h_0)_{(0)}$ acts on $A_{(a, b/N)}$ by the scalar $a - b$.
\end{lemma}

\begin{proof}
The modes of $E,F$ and $h_0$ commute with $H$ because the three states
are invariant. The Heisenberg zero mode $\gamma_0(0)$ has eigenvalue
$(\gamma_0,(a,b/N))=(a-b)/N$ on $A_{(a,b/N)}$. Thus
$(h_0)_{(0)}$ acts by $a-b$, and its commutators with the modes of
$E,F$ give the first two displayed identities.

The zero-momentum summand of $A$ is
$W_{\bar0,\bar0}\otimes\pi_0$, where $W_{\bar0,\bar0}=(V^\natural)^g$.
Since $(V^\natural)_0=\C\mathbf1$ and $(V^\natural)_1=0$, its weight-one
space is exactly the rank-two Heisenberg space, its weight-zero space
is $\C\mathbf1$, and it has no negative weights. Hence $E_{(j)}F=0$
for $j\ge2$ and $E_{(0)}F$ belongs to the Heisenberg space.
For $u\in\mathfrak h_L$, write $J_u=\mathbf1\otimes u(-1)\mathbf1$.
The Heisenberg commutator formula and the absence of oscillator
excitations in $E,F$ give
\[
(J_u)_{(1)}E=(J_u)_{(1)}F=0,\qquad
(J_u)_{(0)}E=(u,\gamma_0)E.
\]
By Borcherds' commutator formula,
$[(J_u)_{(1)},E_{(0)}] = ((J_u)_{(0)}E)_{(1)} + ((J_u)_{(1)}E)_{(0)} = (u,\gamma_0)E_{(1)}$, so
\begin{align*}
(J_u)_{(1)}(E_{(0)}F)
&=[(J_u)_{(1)},E_{(0)}]F
=(u,\gamma_0)E_{(1)}F
=N(u,\gamma_0)\mathbf1.
\end{align*}
Nondegeneracy of the Heisenberg pairing now gives
$E_{(0)}F=N\mathbf1\otimes\gamma_0(-1)\mathbf1=h_0$.
Finally Borcherds' commutator formula yields
\[
[E_{(\ell)},F_{(-\ell)}]
=(E_{(0)}F)_{(0)}+\ell(E_{(1)}F)_{(-1)}
=(h_0)_{(0)}+N\ell\,\id.
\]
\end{proof}

\subsection{An injection into the low untwisted weights}
Fix $n\ge1$ with $c_g(n)>0$ and put
\[
 \ell=\lceil n/N\rceil,\qquad
 \alpha=(1,n/N),\qquad
 \beta=\alpha-\gamma_0=(0,(n+1)/N).
\]
Here $\alpha,\beta$ are momenta. For $v\in V^\natural(g)_{1+n/N}$
put $\widetilde v=v\otimes e^\alpha\in A_\alpha$. Its total weight
is one.

\begin{lemma}\label{lem:Fl_inj}
The map $\widetilde v\mapsto F_{-\ell}\widetilde v$ is injective
on this subspace. Its oscillator expansion gives an $H$-equivariant
injection
\[
 \Phi=\bigoplus_{s=0}^{1+\ell}\phi_s:
 V^\natural(g)_{1+n/N}\hookrightarrow
 \bigoplus_{s=0}^{1+\ell}(W_{\bar0,\overline{n+1}})_s
 \ \subseteq\ \bigoplus_{s=0}^{1+\ell}V^\natural_s .
\]
In particular there is only one copy of each internal weight space
in the last direct sum.
\end{lemma}

\begin{proof}
By Lemma~\ref{lem:sl2}, the $H_\ell$-weight of $\widetilde v$ is
$\lambda=N\ell-n+1\ge1$. The vector $E_\ell^k\widetilde v$ has
momentum $(k+1,(n-k)/N)$ and total weight $1-k\ell$. Subtracting the
momentum contribution, its internal plus oscillator weight is
\[
 1-k\ell+\frac{(k+1)(n-k)}{N}
 =-\frac{k^2}{N}+\left(\frac{n-1}{N}-\ell\right)k+1+\frac nN .
\]
This is negative for sufficiently large $k$. All twisted sectors
have nonnegative weights \cite[Theorem~2.2.9]{Car16}, and oscillator
degrees are nonnegative. Thus $E_\ell$ is locally nilpotent on the
vectors in question. If $F_{-\ell}\widetilde v=0$, the commutators
in Lemma~\ref{lem:sl2} give by induction
\[
 F_{-\ell}E_\ell^j\widetilde v
 =-j(\lambda+j-1)E_\ell^{j-1}\widetilde v\qquad(j\ge1).
\]
For $v\ne0$ the least $j>0$ with $E_\ell^j\widetilde v=0$
contradicts this identity. This proves injectivity.

We now extract the internal components. Write $X_v(z)=Y_A(F,z)(v\otimes e^\alpha)$ for
$v\in V^\natural(g)_{1+n/N}$. For $u\in\mathfrak h_L$ and $j>0$,
the ordinary vertex-algebra commutator formula, applied to the
Heisenberg highest-weight state $F$, gives
\[
[u(j),Y_A(F,z)]=-(u,\gamma_0)z^jY_A(F,z).
\]
Since $u(j)(v\otimes e^\alpha)=0$, it follows that
$u(j)X_v(z)=-(u,\gamma_0)z^jX_v(z)$. Put
\[
C_v(z)=\exp\!\left(\sum_{j\ge1}\frac{\gamma_0(-j)}{j}z^j\right)X_v(z).
\]
These formal products are well-defined coefficientwise by lower
truncation of $X_v(z)$. The Heisenberg relation
$[u(j),\gamma_0(-k)]=j\delta_{j,k}(u,\gamma_0)$ implies
$u(j)C_v(z)=0$ for all $u$ and $j>0$.
The common kernel of the positive Heisenberg modes in $\pi_\beta$
is precisely its oscillator vacuum line (the momentum pairing is
nondegenerate). Thus all coefficients of $C_v(z)$ belong to
$W_{\bar0,\overline{n+1}}\otimes\C e^\beta$.

Define $B_k(\gamma_0)$ by
\[
\exp\!\left(-\sum_{j\ge1}\frac{\gamma_0(-j)}{j}z^j\right)\mathbf1
=\sum_{k\ge0}B_k(\gamma_0)z^k.
\]
Each $B_k(\gamma_0)$ is nonzero since its $\gamma_0(-1)^k$
coefficient is $(-1)^k/k!$. The coefficient of $z^p$ in $X_v(z)$
has total weight $p+2$. Multiplication by the exponential defining
$C_v(z)$ preserves the difference between total weight and power of
$z$. Since $\beta$ is isotropic, we can therefore write
\[
 C_v(z)=\sum_{s\ge0}\phi_s(v)\otimes e^\beta z^{s-2},
 \qquad \phi_s(v)\in(W_{\bar0,\overline{n+1}})_s.
\]
The sum starts at $s=0$ because the internal factor is untwisted.
Undoing the exponential and taking the coefficient of $z^{\ell-1}$
gives
\begin{equation}\label{eq:extract}
 F_{-\ell}\widetilde v
 =\sum_{s=0}^{1+\ell}\phi_s(v)\otimes B_{1+\ell-s}(\gamma_0)
         \otimes e^\beta .
\end{equation}
All operations commute with $H$. Since the output has first
coordinate zero, $H$ acts there by the usual action on $V^\natural$
and trivially on oscillators. Thus the $\phi_s$ are $H$-equivariant.
If they all vanish in this range, the left side of~\eqref{eq:extract}
is zero and hence $v=0$.
\end{proof}

\subsection{Separating the vacuum module}
Write $\mathcal P_h=\{v\in V^\natural_h:L_jv=0\text{ for all }j>0\}$.
We use the following facts at central charge $24$
\cite[Lemmas~3.1.2--3.1.3]{Car16}. At positive real highest weight
$h$, the Verma module $M(24,h)$ is irreducible. The vacuum module
$L(24,0)$ is the quotient of $M(24,0)$ by the submodule generated
by $L_{-1}\mathbf1$. Its Poincar\'e--Birkhoff--Witt (PBW) basis
consists of partitions with all parts at least two. There is an
$H$-stable decomposition
\begin{equation}\label{eq:V_vir_decomp}
 V^\natural=L(24,0)\oplus
 \bigoplus_{h\ge2} M(24,h)\otimes\mathcal P_h .
\end{equation}
The sum over $h\ge2$ is the orthogonal complement of $L(24,0)$
for the invariant bilinear form. Indeed, the Virasoro adjoint
relation $L_j^*=L_{-j}$ pairs inequivalent irreducibles trivially.
Below $M(24,h)_j$ denotes level $j$, of conformal weight $h+j$.

In $V^\natural(g)_{1+n/N}$ put
$P_+=U(\Vir)e_1\cap V^\natural(g)_{1+n/N}$.
Here $U(\Vir)$ denotes the enveloping algebra. Define
\[
 P^\perp=\{v\in V^\natural(g)_{1+n/N}:
 (v\otimes e^\alpha,a\otimes e^{-\alpha})_A=0
 \text{ for every } a\in U(\Vir)f_{-1}\cap W_{\overline{-1},\overline{-n}}\}.
\]
This definition uses the pairing at the actual momenta $\alpha,-\alpha$.

\begin{lemma}\label{lem:perp_split}
There is an $H$-stable direct sum
$V^\natural(g)_{1+n/N}=P_+\oplus P^\perp$ with trivial action on
$P_+$. The restriction of $\Phi$ gives an injection
\[
 P^\perp\hookrightarrow
 \bigoplus_{s=2}^{1+\ell}\bigl(V^\natural_s\cap L(24,0)^\perp\bigr).
\]
\end{lemma}

\begin{proof}
If $N\nmid n+1$, the shift from $\Delta$ is nonintegral, so
$P_+=0$. Also $U(\Vir)f_{-1}$ has second residue $\bar1$, whereas
$\overline{-n}\ne\bar1$, giving $P^\perp=V^\natural(g)_{1+n/N}$.
Every output $\phi_s(v)$ lies in the $g$-eigenspace of eigenvalue
$e^{2\pi i(n+1)/N}\ne1$. It pairs trivially with the $g$-fixed
vacuum module.

Now suppose $N\mid n+1$. The internal sectors at $\alpha,-\alpha$
are those at $\gamma_0,-\gamma_0$, respectively.
The oscillator-free ground lines at these new momenta pair
nontrivially. Indeed they are the entire lowest total weight spaces
at the two momenta, and the pairing of opposite momenta is perfect
at each total weight. Internal Virasoro modes satisfy
$(L_j^{\rm int})^*=L_{-j}^{\rm int}$ for this pairing.
The two ground modules are irreducible $M(24,\Delta)$ since
$\Delta>0$. The radicals of their restricted pairing are submodules
and do not contain the ground vectors. The restricted pairing is
therefore perfect at each level. At level $(n+1)/N$ this gives the
claimed direct sum. Both summands are $H$-stable since $H$ preserves
the form and fixes $e_1,f_{-1}$, and $H$ acts trivially on $P_+$.

Take $v\in P^\perp$, $u\in L(24,0)_s$, and $k=1+\ell-s\ge0$.
Here $\beta$ has both residues zero. Choose $q'\in\pi_{-\beta}$
of oscillator degree $k$ pairing nontrivially with
$B_k(\gamma_0)\otimes e^\beta$. Then $u\otimes q'\in A_{-\beta}$.
By the factorization of the form \cite[Proposition~3.1.8]{Car16}
and separate self-adjointness of the two weight operators,
only the term indexed by $s$ in~\eqref{eq:extract} contributes.
For some $C\ne0$ we get
\begin{equation}\label{eq:orth}
 C(\phi_s(v),u)_{V^\natural}
 =(F_{-\ell}\widetilde v,u\otimes q')_A
 =-(\widetilde v,F_{(\ell)}(u\otimes q'))_A .
\end{equation}
Here the internal pairing on $W_{\bar0,\bar0}=(V^\natural)^g$
is proportional to the restricted invariant form, by irreducibility
over the fixed-point vertex algebra.

To see that the last expression vanishes, use the skew-symmetry identity in $A$
\[
 Y_A(F,z)(u\otimes q')=
 e^{zL_{-1}^{\rm tot}}Y_A(u\otimes q',-z)F .
\]
The internal factor on the right before translation is, up to the
tensor product normalization,
$Y_{V^\natural(g^{-1})}(u,-z)f_{-1}$. Since $u$ belongs to the
vertex subalgebra generated by the conformal vector, all its modes
preserve $U(\Vir)f_{-1}$. Translation also preserves this property,
as $L_{-1}^{\rm tot}=L_{-1}^{\rm int}+L_{-1}^{\rm lat}$.
Hence $F_{(\ell)}(u\otimes q')$ lies in
$U(\Vir)f_{-1}\otimes\pi_{-\alpha}$. Its positive oscillator
degrees are orthogonal to $\widetilde v$, and its oscillator-free
part pairs to zero by the definition of $P^\perp$.
Equation~\eqref{eq:orth} proves the required orthogonality.
In both cases $\phi_0$ vanishes on $P^\perp$ and $\phi_1=0$ since
$V^\natural_1=0$. The result follows from Lemma~\ref{lem:Fl_inj}.
\end{proof}

\subsection{Putting the images in a single weight}
\begin{theorem}[Graded $H$-equivariant injections for all Fricke classes]\label{thm:graded_all}
Let $g \in \M$ be any nontrivial Fricke element of level $N \ge 2$ with $H = C_{\M}(g)$. For
every integer $n \ge 1$ with $c_g(n) > 0$, there exists an $H$-equivariant linear injection
\[
\iota_n : V^\natural(g)_{1+n/N} \hookrightarrow V^\natural_{1+n}.
\]
\end{theorem}

\begin{proof}
Set $D := 1 + n$ and $\ell := \lceil n/N \rceil$. By~\eqref{eq:V_vir_decomp}, $V^\natural_D
= L(24,0)_D \oplus \bigoplus_{h=2}^{D} M(24, h)_{D-h} \otimes \mathcal{P}_h$. We embed
$P^\perp$ into $V^\natural_D \cap L(24,0)^\perp$ and $P_+$ into $L(24,0)_D$ separately.

\emph{The complement of the vacuum module.}
By Lemma~\ref{lem:perp_split}, $\Phi|_{P^\perp}$ embeds $P^\perp$ $H$-equivariantly into
$\bigoplus_{h=2}^{1+\ell} (\bigoplus_{w=h}^{1+\ell} M(24,h)_{w-h}) \otimes \mathcal{P}_h$.
If $n = 1$, then $\ell = 1$ and $D = 2$, so only $w = 2$ occurs and the identity map embeds
$V^\natural_2 \cap L(24,0)^\perp$ into itself.

Assume now $n \ge 2$. Since $N \ge 2$, $\ell = \lceil n/N \rceil \le \lceil n/2 \rceil \le
\frac{n+1}{2}$, so $2\ell \le n + 1$ and $\ell \le n - 1$. Thus for every $w \in \{2, \dots,
1+\ell\}$ and $h \in \{2, \dots, w\}$,
\[
D - w \ge n - \ell \ge 1,
\qquad
(D - w) - (w - h) \ge n + 3 - 2w \ge n + 1 - 2\ell \ge 0.
\]
Every part of a partition of $w-h$ is thus at most $D-w$. This also allows the empty
partition when $w=h$. Define the $H$-equivariant linear map
\[
\Psi : \bigoplus_{w=2}^{1+\ell} \bigl(V^\natural_w \cap L(24,0)^\perp\bigr) \longrightarrow
V^\natural_D \cap L(24,0)^\perp,
\qquad
\sum_{w=2}^{1+\ell} u_w \longmapsto \sum_{w=2}^{1+\ell} L_{-(D-w)} u_w.
\]
Fix a basis of each $\mathcal P_h$. On $M(24,h)_{w-h} \otimes \mathcal{P}_h$, $\Psi$ sends a
PBW basis vector $L_{-\mu_1}\cdots L_{-\mu_s} v$ ($v \in \mathcal{P}_h$) to the
already-ordered PBW basis vector $L_{-(D-w)} L_{-\mu_1}\cdots L_{-\mu_s} v \in M(24,h)_{D-h}
\otimes \mathcal{P}_h$, whose largest part has value $D-w$ (it need not occur with
multiplicity
one). The value of the largest part determines $w$, and for fixed $w$
deleting one occurrence of that part recovers the original PBW
partition. Thus the images of all PBW basis vectors are distinct,
so $\Psi$ is injective, and $\Psi \circ \Phi|_{P^\perp} : P^\perp \hookrightarrow
V^\natural_D \cap L(24,0)^\perp$ is an $H$-equivariant injection.

\emph{The ground module.}
The space $P_+ = U(\Vir)e_1 \cap V^\natural(g)_{1+n/N}$ is nonzero if and only if $k :=
(n+1)/N$ is a positive integer. In that case, $P_+ \cong M(24, 1-1/N)_k$ has PBW basis
$\{L_{-\lambda_1}\cdots L_{-\lambda_s} e_1 : \lambda = (\lambda_1 \ge \dots \ge \lambda_s
\ge 1) \vdash k\}$. Define
\[
\iota_n^+ : P_+ \longrightarrow L(24,0)_D,
\qquad
L_{-\lambda_1}\cdots L_{-\lambda_s} e_1 \longmapsto L_{-N\lambda_1}\cdots L_{-N\lambda_s}
\mathbf{1}.
\]
Because $N \ge 2$ and $\lambda_i \ge 1$, every part satisfies $N\lambda_i \ge 2$, and the
total weight is $Nk = n + 1 = D$. Thus the image vectors are distinct PBW basis elements of
$L(24,0)_D$, so $\iota_n^+$ is injective. It is $H$-equivariant because $H$ acts trivially
on both $P_+$ and $L(24,0)_D$. Combining $\Psi \circ \Phi|_{P^\perp}$ and $\iota_n^+$ on
$P_+ \oplus P^\perp$ completes the proof.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main_dichotomy}(1)]
Take the identity for $g=1$. Otherwise the real simple root lines
are trivial $H$-modules. Use any isomorphism between them and apply
Lemma~\ref{lem:embedding} to the injections from
Theorem~\ref{thm:graded_all}. To see properness, choose a weight
$k$ on which $g$ acts nontrivially. Such a weight exists by
faithfulness on $V^\natural$, and $k\ge2$. The eigenvalues are
roots of unity, so
\[
 c_g(k-1)=\operatorname{Re}\Tr(g\mid V^\natural_k)
 <\dim V^\natural_k=c(k-1).
\]
Here $c_g(k-1)$ is real by~\eqref{eq:graded_dim}. The map misses a
nonzero subspace in degree $(1,k-1)$.
\end{proof}

\section{Vanishing for non-Fricke classes}\label{sec:nonfricke}

We now prove parts~(2) and~(3) of Theorem~\ref{thm:main_dichotomy}. Throughout this section,
$M$ and $M_g$ denote the algebraic direct sums of their root spaces over $\C$.

\subsection{Abelian subalgebras of the Monster Lie algebra}

\begin{lemma}[Maximum dimension of abelian subalgebras of $M$]\label{lem:abelian_M}
If $\mathfrak{a} \subset M$ is an abelian Lie subalgebra, then $\dim \mathfrak{a} \le 3$,
and equality is attained.
\end{lemma}

\begin{proof}
Collapse the $II_{1,1}$-bigrading $(m,n)$ to the integer grading $d = m + n$, and denote the
degree-$d$ component by $M^{(d)}$. The real simple root $(1,-1)$ has degree $0$, while every
positive imaginary simple root $(1,n)$ ($n \ge 1$) has degree $1 + n > 0$. By Jurisich's
decomposition~\cite[Corollary~6.1]{Jur98}, the $\mathfrak{sl}_2$-strings of each imaginary
simple root preserve $d = m + n$, giving
\[
M^{(<0)} = \mathfrak{u}^-, \qquad M^{(0)} \cong \mathfrak{gl}_2, \qquad M^{(>0)} = \mathfrak{u}^+,
\]
where $\mathfrak{u}^+$ and $\mathfrak{u}^-$ are free Lie algebras. By the Shirshov--Witt
theorem~\cite[Theorem~2.5]{Reu93}, every subalgebra of a free Lie algebra is free, so every
abelian subalgebra of $\mathfrak{u}^+$ or $\mathfrak{u}^-$ has dimension at most~$1$.

Let $\mathfrak{a} \subset M$ be a finite-dimensional abelian subalgebra, and filter it by
$F_d \mathfrak{a} := \mathfrak{a} \cap \bigoplus_{j \le d} M^{(j)}$. Because $M =
\bigoplus_{j \in \Z} M^{(j)}$ is the algebraic direct sum, each element of $\mathfrak{a}$
has finitely many homogeneous components, so $\dim \gr \mathfrak{a} = \dim \mathfrak{a}$ and
$\gr \mathfrak{a}$ embeds as a graded abelian subalgebra into $\gr M \cong M$. Thus
$(\gr\mathfrak{a})^{(>0)} \subset \mathfrak{u}^+$ and $(\gr\mathfrak{a})^{(<0)} \subset
\mathfrak{u}^-$ each have dimension at most~$1$, while $(\gr\mathfrak{a})^{(0)} \subset
\mathfrak{gl}_2$ has dimension at most~$2$. Moreover, any $2$-dimensional abelian subalgebra
of $\mathfrak{gl}_2$ contains the center $\C I$ (since the centralizer of any non-scalar
$2\times 2$ matrix $X$ is $\C I + \C X$).

The grading element $D \in \mathfrak{h}$ defined by $(m,n)(D) = m + n$ satisfies $[D, z] = d
z$ for $z \in M^{(d)}$ and spans the center of $\mathfrak{gl}_2$. If $\dim
(\gr\mathfrak{a})^{(0)} = 2$, then $D \in (\gr\mathfrak{a})^{(0)}$, forcing
$(\gr\mathfrak{a})^{(<0)} = (\gr\mathfrak{a})^{(>0)} = 0$ and hence $\dim \mathfrak{a} = 2
\le 3$. Otherwise $\dim (\gr\mathfrak{a})^{(0)} \le 1$, giving $\dim \mathfrak{a} =
\dim\gr\mathfrak{a} \le 1 + 1 + 1 = 3$. Since any four linearly independent commuting
elements would span a $4$-dimensional abelian subalgebra, the bound $\dim \mathfrak{a} \le
3$ holds for arbitrary $\mathfrak{a}$.

To verify equality, pick $0 \neq e \in M_{1,-1}$ and take $x \in M_{1,1}$, $y \in M_{-1,-1}$
corresponding to distinct imaginary simple root indices (out of $196884$ available
indices~\cite[\S7]{Bor92}). Then $[x,y] = 0$ by the defining relations, while $[e,x] \in
M_{2,0} = 0$ and $[e,y] \in M_{0,-2} = 0$. Since $e, x, y$ have distinct bidegrees, they
span a $3$-dimensional abelian subalgebra of $M$.
\end{proof}

\subsection{The positive isotropic ray}

Tan \cite[Theorem~4.3]{Tan25} describes the Heisenberg subalgebra
in the structure of non-Fricke monstrous Lie algebras. For the
vanishing theorem we need only its positive part. We compute the
dimension contributed by one period directly in the quantized
model, keeping the level in the grading.

Let $g \in \M$ be a non-Fricke element and let $N$ be the level of $T_g$. Continuing the
convention that integer coordinates $(a,b)$ represent momentum $(a, b/N)$, the root pairing
on $M_g$ is
\[
\langle (a,b), (c,d) \rangle_N = -\frac{ad + bc}{N}.
\]

\begin{lemma}[Positive norm-zero abelian subalgebra of $M_g$]\label{lem:nonfricke_abelian}
For every non-Fricke element $g \in \M$, the subspace $\bigoplus_{a > 0} (M_g)_{a,0}$ is an
abelian subalgebra of $M_g$, and
\begin{equation}\label{eq:normzero_24}
\sum_{a=1}^{N} \dim (M_g)_{a,0} = 24.
\end{equation}
\end{lemma}

\begin{proof}
Use the unrolled grading of~\cite[Theorem~2.5.4]{Car16} with the level
$N$. The generalized cyclic orbifold in~\cite[Definition~3.3]{Car18}
is the sum of its $(\bar a,\bar0)$ components over $a$ modulo $N$.
This convention is essential when the order is smaller than the level.
By~\cite[Theorem~4.5]{Car18}, this orbifold is $V_\Lambda$ for every
non-Fricke $g$, including anomalous classes. The no-ghost theorem,
as used explicitly in the proof of~\cite[Theorem~5.2]{Car18}, identifies
$(M_g)_{a,0}$ for $a\ne0$ with $(W_{\bar a,\bar0})_1$.
Consequently
\[
\sum_{a=1}^{N}\dim(M_g)_{a,0}
=\dim(V_\Lambda)_1=24.
\]
Commutativity on this ray follows from
\cite[Theorem~5.2 and its proof]{Car18}. In detail, on the positive
ray the internal weight-one zero product is the bracket on
$(V_\Lambda)_1$, which is zero. The possible double-pole term
from the internal pairing contributes a Heisenberg oscillator
parallel to the sum momentum. For $a,b>0$ this momentum is nonzero,
and the term is proportional to the translation of the corresponding
weight-zero momentum state, hence vanishes in physical states modulo
the radical. To make the last step explicit, the double pole can
occur only when the internal output has a vacuum component.
For $\delta=(a+b,0)$, the corresponding oscillator is a multiple of
$\delta(-1)e^\delta=L_{-1}^{\rm lat}e^\delta$. Its tensor product
with the internal vacuum is $L_{-1}^{\rm tot}$ of a weight-zero
state, orthogonal to physical states by adjointness with
$L_1^{\rm tot}$. Equivalently, the BKM commutativity criterion for
orthogonal positive isotropic roots applies. The multiplicities
repeat with period $N$ by~\eqref{eq:ng}.
\end{proof}

\begin{theorem}[Homomorphism rigidity for non-Fricke classes]\label{thm:nonfricke_zero}
Let $g \in \M$ be any non-Fricke element, and let $M_g$ be Carnahan's quantized monstrous
Lie algebra over $\C$. Then every complex Lie algebra homomorphism $\varphi : M_g \to M$ is
identically zero.
\end{theorem}

\begin{proof}
Let $K := \ker\varphi$. By Lemmas~\ref{lem:abelian_M} and~\ref{lem:nonfricke_abelian}, the
image under $\varphi$ of the $24$-dimensional abelian subalgebra $\bigoplus_{a=1}^{N}
(M_g)_{a,0}$ has dimension at most~$3$, so $K \cap \bigoplus_{a=1}^{N} (M_g)_{a,0} \neq 0$.
Because $K$ is an ideal of $M_g$, it is stable under $\ad(\mathfrak{h}_{M_g})$. Choosing a
Cartan element in $\mathfrak{h}_{M_g}$ that separates the finitely many roots $(a,0)$ ($1
\le a \le N$) appearing in a nonzero element of $K \cap \bigoplus_{a=1}^N (M_g)_{a,0}$ and
applying Lagrange interpolation in its adjoint action yields a nonzero homogeneous element
\[
0 \neq x \in K \cap (M_g)_{a_0,0} \qquad \text{for some } a_0 > 0.
\]

Use the invariant form $B=B_g$ with the momentum normalization of
Section~\ref{sec:setup}. By nondegeneracy~\cite[Proposition~3.2.6]{Car16}, there exists $y
\in (M_g)_{-a_0,0}$ with $B(x,y) \neq 0$. Let $h_\alpha \in \mathfrak{h}_{M_g}$ denote the
Cartan element dual to a root $\alpha$. For every $h \in \mathfrak{h}_{M_g}$, invariance
gives $B([x,y], h) = \alpha(h) B(x,y)$ for $\alpha = (a_0,0)$, whence $[x,y] = B(x,y)\,
h_{(a_0,0)}$ and thus $h_{(a_0,0)} \in K$. On any root space $(M_g)_{a,b}$,
$\ad(h_{(a_0,0)})$ acts by $\langle (a_0,0), (a,b) \rangle_N = -a_0 b/N$, which is nonzero
whenever $b \neq 0$. Hence $(M_g)_{a,b} \subset K$ for every root $(a,b)$ with $b \neq 0$.

Now consider the root $\gamma := (N, N)$. Both residues vanish, so its internal sector is
$W_{\bar 0, \bar 0} = (V^\natural)^g$, and since $\langle \gamma, \gamma \rangle_N = -2N
\neq 0$, the no-ghost theorem identifies $(M_g)_\gamma$ with the full internal weight space
of conformal weight $1 - \frac{1}{2}\langle \gamma, \gamma \rangle_N = 1 +
N$~\cite[Theorem~2.5.4, Proposition~3.2.6]{Car16}. The Virasoro descendant
$L_{-(N+1)}\mathbf{1}$ is $\M$-invariant (hence lies in $(V^\natural)^g$) and nonzero, since
for $k = N + 1 \ge 2$ we have
\[
L_k L_{-k} \mathbf{1} = \frac{c}{12}(k^3 - k)\mathbf{1} = 2(k^3 - k)\mathbf{1} \neq 0.
\]
Therefore $(M_g)_\gamma \neq 0$. Since the second coordinate of $\gamma$ is $N \neq 0$, we
have $(M_g)_\gamma \subset K$. Pairing a nonzero vector in $(M_g)_\gamma$ with
$(M_g)_{-\gamma}$ yields $h_\gamma \in K$. Because $(a_0,0)$ and $(N,N)$ are linearly
independent, $h_{(a_0,0)}$ and $h_\gamma$ span the entire $2$-dimensional Cartan subalgebra
$\mathfrak{h}_{M_g} \subset K$. Every nonzero root evaluates nontrivially on
$\mathfrak{h}_{M_g}$, so every root space of $M_g$ lies in $K$. Thus $K = M_g$ and $\varphi
= 0$.
\end{proof}

\begin{example}[Explicit check for $g \in 2B$]\label{ex:2B_check}
For $g \in 2B$ ($N = 2$), Paquette, Persson, and Volpato~\cite[eqs.~(6.8)--(6.11)]{PPV16}
give the expansions
\begin{align*}
T_{2B}(\tau) &= \left(\frac{\eta(\tau)}{\eta(2\tau)}\right)^{24} + 24 = q^{-1} + 276\,q - 2048\,q^2 + O(q^3), \\
\Tr_{V^\natural(2B)}\, q^{L_0 - 1} &= 24 + 4096\,q^{1/2} + 98304\,q + O(q^{3/2}).
\end{align*}
The lowest conformal weight of $V^\natural(2B)$ is $1$ with multiplicity $24$ (while $4096$
corresponds to conformal weight $3/2$). Accordingly, $\dim(M_{2B})_{a,0} = 24$ for every odd
$a > 0$ and $0$ for every even $a > 0$, so $(M_{2B})_{1,0}$ alone is a $24$-dimensional
abelian subalgebra obstructing any embedding into $M$.
\end{example}

\subsection{The family of Lie superalgebras}\label{sec:super}

In~\cite[\S10]{Bor92}, Borcherds also considered constructing a rank-$2$ Lie superalgebra
$M_g^{\mathrm{sup}}$ whose simple root $(1,n)$ has super-multiplicity $c_g(n) = \Tr(g \mid
V^\natural_{n+1})$ (allowing odd simple roots when $c_g(n) < 0$).

By a standard rank-two realization here we mean the BKM superalgebra
with even real simple root $(1,-1)$, and with nonnegative integers
$a_n,b_n$ of even and odd imaginary simple root generators of degree
$(1,n)$, $n\ge1$, satisfying $a_n-b_n=c_g(n)$, with the prescribed common
rank-two Cartan realization and the usual BKM super-relations. We include no additional
simple generators in degree $(1,0)$.
No uniqueness of the superalgebra is asserted from the superdimension
alone. A bracket-preserving linear map to $M$ means a complex-linear
map preserving the superbracket on the source and the ordinary
bracket on the target for every pair of homogeneous elements. We impose no grading condition.

\begin{proposition}[The superalgebra case]\label{prop:super_zero}
Let $g \in \M$ be non-Fricke.
\begin{enumerate}
\item The McKay--Thompson series $T_g(\tau) = q^{-1} + \sum_{n \ge 1} c_g(n)\, q^n$ has
infinitely many positive and infinitely many negative coefficients $c_g(n)$.
\item Every bracket-preserving linear map $\psi$ from any standard rank-$2$ realization of
Borcherds' \S10 Lie superalgebra $M_g^{\mathrm{sup}}$ into the ordinary Lie algebra $M$ is
identically zero.
\end{enumerate}
\end{proposition}

\begin{proof}
(1) Because $g$ is non-Fricke, $T_g(-1/\tau)$ is holomorphic at $\infty$~\cite[proof of Proposition~4.2]{Car18}, so $T_g(it)$ remains bounded as $t \downarrow 0$ (i.e., $q = e^{-2\pi t} \uparrow 1$). On the other hand, $T_g$ has infinitely many nonzero Fourier coefficients. Otherwise $T_g$ would be a Laurent polynomial in $q$, whereas its invariance group contains some principal congruence subgroup $\Gamma(L)$, and the matrix $\bigl(\begin{smallmatrix} 1 & 0 \\ L & 1 \end{smallmatrix}\bigr)$ sends the pole at $\infty$ to $1/L$, where a Laurent polynomial in $q$ is bounded, a contradiction. Since $c_g(n) \in \Z$ by \cite[\S10]{Bor92}, if $c_g(n)$ were eventually nonnegative (respectively, eventually nonpositive), then $T_g(it)$ would diverge to $+\infty$ (respectively, $-\infty$) as $q \uparrow 1$, contradicting boundedness. Thus both signs occur infinitely often.

(2) Choose any $n > 0$ with $c_g(n) < 0$, and let $e, f$ be a corresponding pair of odd
simple root generators of $M_g^{\mathrm{sup}}$ with $h := [e,f]$ and $[h,e] = a_{ii} e$,
where $a_{ii} = -2n \neq 0$. The super-Jacobi identity gives
\[
[[e,e], f] = 2[e, [e,f]] = -2 a_{ii} e \neq 0.
\]
In the ordinary Lie algebra $M$, $[u,u] = 0$ identically, so $\psi([e,e]) = [\psi(e),
\psi(e)] = 0$. Applying $\psi$ to the identity above gives $-2 a_{ii} \psi(e) =
[\psi([e,e]), \psi(f)] = 0$, whence $\psi(e) = 0$ and $\psi(h) = [\psi(e), \psi(f)] = 0$.
(For $2B$, the first such index is $n = 2$, where $c_{2B}(2) = -2048$.) By part~(1), picking
two distinct indices $n_1 \neq n_2 > 0$ with $c_g(n_i) < 0$ gives two linearly independent
roots $(1, n_1)$ and $(1, n_2)$ whose coroots $h_1, h_2 \in \ker\psi$ span the
$2$-dimensional Cartan subalgebra of the standard rank-$2$ realization. Since the two Cartan
elements span the entire Cartan subalgebra,
$\psi(h)=0$ for every $h\in\mathfrak h$. For any nonzero root $\alpha$
and $x$ in its root space, choose $h$ with $\alpha(h)\ne0$. Then
\[
\alpha(h)\psi(x)=\psi([h,x])=[\psi(h),\psi(x)]=0.
\]
Hence $\psi$ vanishes on every root space and on the Cartan subalgebra.
No assumption that the kernel is graded is needed.
\end{proof}

Theorem~\ref{thm:nonfricke_zero} and Proposition~\ref{prop:super_zero} prove parts~(2)
and~(3) of Theorem~\ref{thm:main_dichotomy}.

\section{Split real forms and descent for \texorpdfstring{$2A$}{2A}}\label{sec:split}

We now return to Fricke classes $g \in \M$ and study real forms over $\R$.

\begin{definition}[Split real form]
A \emph{bigrading-preserving split real form} of $M_g$ is a real Lie subalgebra $M_{g,\R}
\subset M_g$ with $M_g = M_{g,\R} \otimes_{\R} \C$ (equivalently, the fixed-point subalgebra
$M_g^\tau$ of an antilinear Lie algebra involution $\tau : M_g \to M_g$) such that
$\mathfrak{h}_{\R} := II_{1,1} \otimes_{\Z} \R \subset M_{g,\R}$, i.e.,
$\tau|_{\mathfrak{h}_{\R}} = +\id_{\mathfrak{h}_{\R}}$.
\end{definition}

For any such $\tau$, every $h \in \mathfrak{h}_{\R}$ and $x \in (M_g)_{a,b}$ satisfy $[h,
\tau(x)] = \tau([h,x]) = \overline{\alpha(h)}\,\tau(x) = \alpha(h)\tau(x)$ ($\alpha =
(a,b)$) because $\alpha(h) \in \R$. Hence $\tau$ preserves every root space $(M_g)_{a,b}$
individually, and $(M_g)_{a,b} = (M_g)_{a,b}^\tau \otimes_{\R} \C$.

Compatibility with an action means that its operators commute with
$\tau$. We identify the first column with $V^\natural(g)$ by the
direct sum of~\eqref{eq:root_id}, using the lifted equivariant
identifications of~\eqref{eq:ng}.

\begin{theorem}[Split descent and the centralizer]\label{thm:split_class}
Let $g \in \M$ be a Fricke element and $H = C_{\M}(g)$. The following conditions are equivalent.
\begin{enumerate}
\item $M_g$ admits a bigrading-preserving split real form compatible with the normalized
centralizer action $\rho'(H)$.
\item $M_g$ admits a bigrading-preserving split real form compatible with some lift $T : H
\to \Aut(M_g)$ preserving the first column, whose restriction to $V^\natural(g)$ implements
the canonical $H$-action on $V^\natural$, in the sense that
\[
T(h)\, Y_{V^\natural(g)}(u,z)\, T(h)^{-1} = Y_{V^\natural(g)}(hu, z) \qquad (\forall\, u \in
V^\natural).
\]
\item $g$ belongs to the conjugacy class $1A$ or $2A$.
\end{enumerate}
\end{theorem}

\begin{proof}
$(1) \Rightarrow (2)$ is immediate because $\rho'(H)$ implements the canonical $H$-action on
$V^\natural$.

To prove $(2)\Rightarrow(3)$, suppose $M_g^\tau$ is a bigrading-preserving split real form
compatible with a lift $T$ as in~(2). On the irreducible $g$-twisted module $V^\natural(g)$,
both $T(g)$ and $U = \rho'(g)|_{V^\natural(g)}$ intertwine $g \in \Aut(V^\natural)$, so
$T(g) = \lambda U$ for some $\lambda \in \C^\times$ by Schur's lemma. Since $\tau$ preserves
each root space $(M_g)_{1,m}$ and commutes with $T(g)$, $\Tr(T(g) \mid (M_g)_{1,m}) \in \R$
for every nonzero $(M_g)_{1,m}$. For $m = -1$ ($\dim(M_g)_{1,-1} = 1$), this gives $\lambda
\in \R^\times$. For every $m \ge 1$ with $c_g(m) > 0$, this gives $c_g(m)\lambda e^{2\pi
i(m+1)/N} \in \R$, hence $e^{2\pi i(m+1)/N} \in \R \cap S^1 = \{\pm 1\}$ and $U^2 =
\id_{V^\natural(g)}$. By Lemma~\ref{lem:order_lattice}(1), $r = \ord(U) \mid 2$, so $\ord(g)
\in \{1,2\}$. The conjugacy classes of elements of order at most~$2$ in $\M$ are $1A$, $2A$,
and $2B$. Class $2B$ is non-Fricke
\cite[eqs.~(6.1)--(6.2) and (6.8)--(6.9)]{PPV16}, leaving
$1A$ and $2A$.

For $(3)\Rightarrow(1)$ we use two constructions. For $g \in 1A$, $M$ carries Borcherds'
standard $\M$-invariant split real form $M_{\R}$~\cite{Bor92}. For $g \in 2A$, the
$2\cdot\B$-invariant split real form $M_{2A,\R}$ is constructed in
Proposition~\ref{prop:2A_real} and Theorem~\ref{thm:2A_split} below.
\end{proof}

\begin{example}[Order and level in classes $3A$, $3C$ and $4B$]\label{ex:3A_4B}
The coefficients below come from \cite[eqs.~(6.16)--(6.17),
(6.23)--(6.24) and (6.36)--(6.37)]{PPV16}. In the notation of that
reference the order is denoted by $N$ and the level by $N\lambda$.
Here we use $r$ for the order and $N$ for the level.
For $3A$, $r=N=3$ and $c_g(1)=783$, so the trace on $(M_g)_{1,1}$
is $783e^{4\pi i/3}$. For $3C$, $r=3$ and $N=9$. The first
positive coefficient is $c_g(2)=248$, giving the trace
$248e^{2\pi i/3}$ on $(M_g)_{1,2}$.

For $4B$ the relevant expansions are
\[
\begin{aligned}
T_{4B}(\tau)&=q^{-1}+52q+834q^3+O(q^5),\\
T_{4B}(-1/\tau)&=q^{-1/8}+52q^{1/8}+834q^{3/8}+O(q^{5/8}).
\end{aligned}
\]
Thus $r=4$, $N=8$ and $\ell_0=2$. The root lattice is
$Q_{4B}=\{(a,b)\in\Z^2:a+b\equiv0\pmod 2\}$. At $m=1$,
the first expression below is the trace of $U$ on $(M_g)_{1,1}$.
The second illustrates the error introduced by substituting the order
for the level in~\eqref{eq:norm_g}.
\[
\underbrace{52e^{2\pi i(1+1)/8}}_{\text{level }N=8}=52i,
\qquad
\underbrace{52e^{2\pi i(1+1)/4}}_{\text{order }r=4}=-52.
\]
\end{example}

\subsection{A split model for the Baby Monster}
Let $\tau_0$ be conjugation with respect to the Monster-invariant
real form $V^\natural_\R$ of \cite{FLM88}. It commutes with $\M$
and fixes the conformal vector. We also use $\tau_0$ for conjugation
on the corresponding first column of $M$ under the real no-ghost
identification \cite[\S\S5--6]{Bor92}.

\begin{proposition}[Intrinsic $2\cdot\B$-invariant real structure on
$V^\natural(2A)$]\label{prop:2A_real}
Let $g \in 2A$ and $H = C_{\M}(g) \cong 2\cdot\B$. There exists an antilinear involution $C
: V^\natural(g) \to V^\natural(g)$ ($C^2 = \id$) that preserves every $L_0$-eigenspace and
commutes with the linear $H$-action $\rho'$ on $V^\natural(g)$.
\end{proposition}

\begin{proof}
On $\overline{V^\natural(g)}$ define
\[
 Y_{\overline{V^\natural(g)}}(u,z)\bar w
  =\overline{Y_{V^\natural(g)}(\tau_0u,z)w},
\]
where conjugation is coefficientwise and leaves the formal variable
unchanged. The eigenvalues of $g$ on $V^\natural$ are real because
$g^2=1$. Thus $\tau_0$ preserves each eigenspace and conjugating the
twisted module identities gives another irreducible $g$-twisted
module. By uniqueness of the irreducible $g$-twisted module~\cite[Theorem~1]{DLM96}, there
is an antilinear bijection $C : V^\natural(g) \to V^\natural(g)$ satisfying
\[
C\bigl(Y_{V^\natural(g)}(u,z)w\bigr) = Y_{V^\natural(g)}(\tau_0 u, z)\, C(w) \qquad
\bigl(\forall\, u \in V^\natural,\; w \in V^\natural(g)\bigr).
\]
Since $\omega_{\Vir} \in V^\natural_{2,\R}$ is fixed by $\tau_0$, $C$ commutes with $L_0$
and preserves each $L_0$-eigenspace.

Because $\tau_0^2 = \id$, $C^2$ is a $\C$-linear automorphism of the irreducible $g$-twisted
module $V^\natural(g)$, so $C^2 = \mu\,\id$ ($\mu \in \C^\times$) by Schur's lemma. Writing
$C(e_1) = \alpha e_1$ ($\alpha \in \C^\times$) on $V^\natural(g)_{1/2} = \C e_1$ gives $\mu
e_1 = C^2(e_1) = |\alpha|^2 e_1$, so $\mu = |\alpha|^2 > 0$. Replacing $C$ by $|\alpha|^{-1}
C$ normalizes $C$ so that $C^2 = \id$.

For $h\in H$, the operator $C\rho'(h)C^{-1}$ implements $h$
on the twisted vertex operators because $\tau_0 h\tau_0=h$.
It fixes the ground line pointwise since $C$ preserves that line
and $\rho'(h)$ fixes it pointwise. The uniqueness proved after
\eqref{eq:norm_action} yields $C\rho'(h)C^{-1}=\rho'(h)$.
\end{proof}

To extend $C$ to the split Lie algebra, take its fixed spaces on
the positive simple root spaces, their real duals on the negative
ones, and $\mathfrak h_\R$ on the Cartan subalgebra. Concretely,
the real dual consists of all opposite vectors whose pairings
with the fixed space are real. In bases dual over $\R$, all BKM
relations are real. Conjugation in these bases extends by the
presentation and commutes with $H$ by duality. Its fixed Lie
algebra, denoted by $M_{2A,\R}$, complexifies to $M_{2A}$.

\begin{theorem}[The split embedding for $2A$]\label{thm:2A_split}
Let $g \in 2A$ and $H \cong 2\cdot\B$, and let $M_{2A,\R}$ be the split real form of
$M_{2A}$ determined by the real simple root spaces $(M_{2A})_{1,n}^C$ ($n = -1$ and $n \ge
1$) and $\mathfrak{h}_{\R} = II_{1,1} \otimes_{\Z} \R$. Then there exists a
grading-preserving, $H$-equivariant Lie algebra embedding
\[
\iota_{\R} : M_{2A,\R} \hookrightarrow M_{\R}
\]
preserving the invariant symmetric bilinear forms and intertwining compatible choices of
Chevalley involutions.
\end{theorem}

\begin{proof}
For the chosen split real source model, choose an $H$-invariant positive
definite real inner product on each real positive simple root space
by averaging over $H$. Choose its orthonormal basis and the opposite
dual basis with respect to the normalized invariant bilinear form.
The Chevalley involution is defined on these bases by
$e_{n,k}\mapsto-f_{n,k}$ and $f_{n,k}\mapsto-e_{n,k}$, and by
$h\mapsto-h$ on the real Cartan subalgebra. It preserves the defining
relations, is real, and commutes with $H$ by invariance of the inner
products and dual pairings. For the split real target $M_\R$, perform
the same construction on its given real simple root spaces. Thus the
Chevalley involutions used in this theorem are chosen to be compatible
with the specified split real structures. The contravariant forms
$-(x,\omega(y))$ are exactly the chosen positive definite forms on
these simple root spaces. The polar decomposition below uses these choices.

Fix $n \ge 1$ with $c_{2A}(n)>0$, let $d := c_{2A}(n) = \dim_{\C}(M_{2A})_{1,n}$, and let
$\iota_n : (M_{2A})_{1,n} \hookrightarrow M_{1,n}$ be the complex $H$-equivariant injection
from Theorem~\ref{thm:graded_all}. Define
\[
A_n := \frac{1}{2}\bigl(\iota_n + \tau_0 \iota_n C\bigr),
\qquad
B_n := \frac{1}{2i}\bigl(\iota_n - \tau_0 \iota_n C\bigr).
\]
Since $\tau_0^2 = \id$ and $C^2 = \id$, we have $\iota_n = A_n + i B_n$, $\tau_0 A_n C =
A_n$, and $\tau_0 B_n C = B_n$, so $A_n$ and $B_n$ restrict to $\R$-linear $H$-equivariant
maps $(M_{2A})_{1,n}^C \to M_{1,n}^{\tau_0}$. In $\R$-bases, the matrix of $A_n + t B_n$ has
real entries linear in $t$. Since $\iota_n = A_n + i B_n$ has rank~$d$, some $d \times d$
minor defines a polynomial $P(t) \in \R[t]$ with $P(i) \neq 0$, hence with finitely many
real roots. Picking $t_0 \in \R$ with $P(t_0) \neq 0$ yields an injective $\R$-linear
$H$-equivariant map $\iota_{n,\R} := A_n + t_0 B_n : (M_{2A})_{1,n}^C \hookrightarrow
M_{1,n}^{\tau_0}$.

Equip $(M_{2A})_{1,n}^C$ and $M_{1,n}^{\tau_0}$ with their positive-definite $H$-invariant
inner products $\langle x,y\rangle_{\omega} = -(x,\omega(y))$. Because $\iota_{n,\R}$ is
injective and $H$-equivariant, $T_n := \iota_{n,\R}^*\iota_{n,\R}$ is symmetric,
positive-definite, and $H$-equivariant. Its unique positive-definite inverse square root
$T_n^{-1/2}$ is a polynomial in $T_n$ (by Lagrange interpolation on the finite positive
spectrum) and hence $H$-equivariant. Setting $\widetilde{\iota}_{n,\R} := \iota_{n,\R}
T_n^{-1/2}$ gives a real $H$-equivariant isometry, and picking unit vectors on the
one-dimensional trivial modules $(M_{2A})_{1,-1}^C$ and $M_{1,-1}^{\tau_0}$ gives
$\widetilde{\iota}_{-1,\R}$. Applying Lemma~\ref{lem:embedding} over $\mathbb{F} = \R$
completes the proof.
\end{proof}

\section{Real forms of compact type}\label{sec:compact}
For a split form conjugation preserves each root space. An antilinear
Chevalley involution pairs opposite root spaces, so the two traces of
$g$ contribute together. We use the term \emph{compact type} in the
following precise sense. No definiteness on the full Lie algebra is
asserted. The real Cartan form has Lorentzian signature.

\begin{definition}[Compact antilinear Chevalley involution]
Let $\mathfrak{g}$ be a centerless BKM algebra as in Lemma~\ref{lem:embedding} over $\C$
with real Cartan subspace $\mathfrak{h}_{\R} = II_{1,1}\otimes_{\Z}\R$ and invariant
symmetric bilinear form $(\cdot,\cdot)$ real-valued on $\mathfrak{h}_{\R}$. A \emph{compact
antilinear Chevalley involution} on $\mathfrak{g}$ is an antilinear Lie algebra involution
$\sigma : \mathfrak{g} \to \mathfrak{g}$ ($\sigma^2 = \id$) with the following properties.
\begin{enumerate}
\item $\sigma|_{\mathfrak{h}_{\R}} = -\id_{\mathfrak{h}_{\R}}$ (so
$\sigma(\mathfrak{g}_\alpha) = \mathfrak{g}_{-\alpha}$ for every root $\alpha \in II_{1,1}$).
\item $(\sigma(x), \sigma(y)) = \overline{(x,y)}$ for all $x, y \in \mathfrak{g}$.
\item The contravariant Hermitian form $\langle x,y\rangle_{\sigma} := -(x, \sigma(y))$ is
positive-definite on every nonzero positive simple root space $\mathfrak{g}_{1,m}$ ($m=-1$
or $m\ge1$).
\end{enumerate}
Its fixed-point subalgebra $\mathfrak{g}^\sigma := \{x \in \mathfrak{g} : \sigma(x) = x\}$
is a real Lie subalgebra satisfying $\mathfrak{g} = \mathfrak{g}^\sigma \oplus
i\mathfrak{g}^\sigma \cong \mathfrak{g}^\sigma \otimes_{\R} \C$, called the associated
\emph{compact-type real form}.
\end{definition}

\begin{proposition}[Invariant involutions]\label{prop:compact_exist}
Let $g \in \M$ be any Fricke element, $H = C_{\M}(g)$, and endow $M_g$ with the normalized
linear $H$-action $\rho'$ of~\eqref{eq:norm_action}.
\begin{enumerate}
\item Both $M_g$ and $M$ admit $H$-invariant compact antilinear Chevalley involutions
$\sigma_{M_g}$ and $\sigma_M$.
\item Any pre-existing compact antilinear Chevalley involution $\sigma_{\mathrm{nat}}$ on
$M_g$ commuting with the original $\widehat{H}$-action $\rho$ automatically commutes with
$\rho'$.
\end{enumerate}
\end{proposition}

\begin{proof}
(1) We construct $\sigma_{M_g}$ on $\mathfrak{g} = M_g$ (the same argument gives an
$\M$-invariant $\sigma_M$ on $M$). For each simple root $\alpha_m = (1,m)$ ($m = -1$ or $m
\ge 1$ with $c_g(m) > 0$), averaging an arbitrary positive-definite Hermitian inner product
over $H$ produces an $H$-invariant positive-definite Hermitian inner product $\langle
\cdot,\cdot\rangle_m$ on $\mathfrak{g}_{1,m}$ (linear in the first variable,
conjugate-linear in the second). By nondegeneracy of $(\cdot,\cdot) : \mathfrak{g}_{1,m}
\times \mathfrak{g}_{-1,-m} \to \C$, each $y \in \mathfrak{g}_{1,m}$ determines a unique
$\sigma_m(y) \in \mathfrak{g}_{-1,-m}$ satisfying
\begin{equation}\label{eq:sigma_def}
\bigl(x, \sigma_m(y)\bigr) = -\langle x, y \rangle_m \qquad (\forall\, x, y \in
\mathfrak{g}_{1,m}).
\end{equation}
Then $\sigma_m : \mathfrak{g}_{1,m} \to \mathfrak{g}_{-1,-m}$ is an antilinear bijection
commuting with $\rho'(H)$. Set $\sigma|_{\mathfrak g_{1,m}}=\sigma_m$ and
$\sigma|_{\mathfrak g_{-1,-m}}=\sigma_m^{-1}$. Define $\sigma|_{\mathfrak{h}}$ to be the
antilinear extension of $-\id_{\mathfrak{h}_{\R}}$. Choosing a
$\langle\cdot,\cdot\rangle_m$-orthonormal basis $\{e_{m,k}\}$ of $\mathfrak{g}_{1,m}$ and
setting $f_{m,k} := -\sigma_m(e_{m,k})$ gives dual bases with $(e_{m,k}, f_{m,\ell}) =
\delta_{k\ell}$, $\sigma(e_{m,k}) = -f_{m,k}$, and $\sigma(f_{m,k}) = -e_{m,k}$. All
Borcherds--Gabber--Kac defining relations are preserved by $\sigma$, so $\sigma$ extends
uniquely to an antilinear Lie algebra involution $\sigma_{M_g}$ commuting with $\rho'(H)$
and satisfying $(\sigma_{M_g}(x), \sigma_{M_g}(y)) = \overline{(x,y)}$.

(2) Since $\widehat{H}$ is finite, $\chi(\widehat{h}) \in S^1$, so
$\overline{\chi(\widehat{h})} = \chi(\widehat{h})^{-1}$. For any $t \in S^1$ and $x \in
(M_g)_{a,b}$, we have $\sigma_{\mathrm{nat}}(x) \in (M_g)_{-a,-b}$ and hence
\[
\sigma_{\mathrm{nat}}\bigl(D_t(x)\bigr) = \bar{t}^a \sigma_{\mathrm{nat}}(x) = t^{-a}
\sigma_{\mathrm{nat}}(x) = D_t\bigl(\sigma_{\mathrm{nat}}(x)\bigr).
\]
Setting $t = \chi(\widehat{h})^{-1} \in S^1$ shows that $D_{\chi(\widehat{h})^{-1}}$
commutes with $\sigma_{\mathrm{nat}}$, so $\rho'(\widehat{h}) = D_{\chi(\widehat{h})^{-1}}
\circ \rho(\widehat{h})$ commutes with $\sigma_{\mathrm{nat}}$.
\end{proof}

\begin{theorem}[Embedding for compact-type real forms]\label{thm:compact_embed}
Let $g \in \M$ be any Fricke element, $H = C_{\M}(g)$, and let $\sigma_{M_g}, \sigma_M$ be
$H$-invariant compact antilinear Chevalley involutions on $M_g$ and $M$ (as in
Proposition~\ref{prop:compact_exist}). Then there exists a grading-preserving,
$H$-equivariant Lie algebra injection $\widetilde{\iota} : M_g \hookrightarrow M$ preserving
the invariant bilinear form and intertwining $\sigma_{M_g}$ and $\sigma_M$
($\widetilde{\iota} \circ \sigma_{M_g} = \sigma_M \circ \widetilde{\iota}$). Restricting to
fixed-point subalgebras yields an injective $H$-equivariant homomorphism of real Lie algebras
\[
\widetilde{\iota}_{\R} : M_g^{\sigma_{M_g}} \hookrightarrow M^{\sigma_M}.
\]
\end{theorem}

\begin{proof}
Equip each positive simple root space $(M_g)_{1,m}$ and $M_{1,m}$ ($m = -1$ or $m \ge 1$
with $c_g(m) > 0$) with its $H$-invariant positive-definite Hermitian inner product $\langle
x,y\rangle_{M_g} := -(x, \sigma_{M_g}(y))_{M_g}$ and $\langle u,v\rangle_M := -(u,
\sigma_M(v))_M$. For $g\ne1$ let $\iota_m$ be the $H$-equivariant injection of
Theorem~\ref{thm:graded_all}. For $g=1$ use the identity as the
initial linear map on each common simple root space, and apply
exactly the same polar-decomposition argument below. This allows the
source and target compact involutions to have been chosen independently.
Let $\iota_m^*$ denote the Hermitian adjoint for the indicated
$H$-invariant positive definite inner products.

Set $T_m := \iota_m^* \iota_m \in \End_H((M_g)_{1,m})$. Since $\iota_m$ is injective, $T_m$
is positive-definite Hermitian and $H$-equivariant, so $T_m^{-1/2}$ is a polynomial in $T_m$
and hence $H$-equivariant. The unitary polar factor $\widetilde{\iota}_m := \iota_m
T_m^{-1/2} : (M_g)_{1,m} \hookrightarrow M_{1,m}$ is $H$-equivariant and
Hermitian-isometric. Choosing unit vectors on $(M_g)_{1,-1}$ and $M_{1,-1}$ yields
$\widetilde{\iota}_{-1}$. Applying Lemma~\ref{lem:embedding} with $\omega_{\mathfrak{g}} =
\sigma_{M_g}$ and $\omega_{\mathfrak{m}} = \sigma_M$ extends $\{\widetilde{\iota}_m\}$ to
$\widetilde{\iota} : M_g \hookrightarrow M$ preserving $(\cdot,\cdot)$ and intertwining
$\sigma_{M_g}$ and $\sigma_M$. Taking fixed points gives $\widetilde{\iota}_{\R} :
M_g^{\sigma_{M_g}} \hookrightarrow M^{\sigma_M}$.
\end{proof}

\begin{corollary}[Trace cancellation and compact fixed-point realization]\label{cor:compact_fixed}
Use the isometry of Theorem~\ref{thm:compact_embed}.
\begin{enumerate}
\item For every $m \ge 1$ with $c_g(m) > 0$, the complexification of $((M_g)_{1,m} \oplus
(M_g)_{-1,-m})^{\sigma_{M_g}}$ is $(M_g)_{1,m} \oplus (M_g)_{-1,-m}$, on which
\[
\Tr\bigl(\rho'(g) \mid (M_g)_{1,m} \oplus (M_g)_{-1,-m}\bigr) = 2
c_g(m)\cos\!\left(\frac{2\pi(m+1)}{N}\right) \in \R.
\]
\item Let $U_m$ be the Hermitian orthogonal complement of
$\widetilde\iota((M_g)_{1,m})$ in $M_{1,m}$, $m\ge1$, and set
$U_m^*=\sigma_M(U_m)$. If the source root is absent, $U_m=M_{1,m}$. For any $\theta \in \R
\setminus \pi\mathbb{Q}$, the automorphism $\Phi(e^{i\theta}) \in \Aut(M)$ acting as $\id$
on $\widetilde{\iota}(M_g)$, as $e^{i\theta}$ on $U_m$, and as $e^{-i\theta}$ on $U_m^*$
commutes with $H$ and $\sigma_M$, and restricts to an $H$-commuting automorphism of
$M^{\sigma_M}$ satisfying
\[
\bigl(M^{\sigma_M}\bigr)^{\Phi(e^{i\theta})} =
\widetilde{\iota}_{\R}\bigl(M_g^{\sigma_{M_g}}\bigr).
\]
\end{enumerate}
\end{corollary}

\begin{proof}
(1) $\rho'(g)$ acts as $e^{2\pi i(m+1)/N}$ on $(M_g)_{1,m}$ and as $e^{-2\pi i(m+1)/N}$ on
$(M_g)_{-1,-m}$, whose traces sum to $2 c_g(m)\cos(2\pi(m+1)/N) \in \R$.

(2) For every positive imaginary simple root of $M$ write its simple
root space as the direct sum of the embedded source simple root space
and its Hermitian orthogonal complement $U_m$. The embedded space is
understood to be zero if the corresponding source root is absent.
The negative simple root space splits into the two corresponding
opposite dual spaces, the complement being $U_m^*=\sigma_M(U_m)$.
The decompositions are $H$-invariant, and cross-pairings between the
image and its complementary dual summands vanish.

Assign auxiliary degree zero to the Cartan subalgebra and to all
embedded simple root generators (including the real root generators),
degree $1$ to $U_m$, and degree $-1$ to $U_m^*$. Choose dual simple
root bases adapted to these decompositions. All the BKM relations are
homogeneous for this auxiliary degree. Nonzero opposite-generator
brackets have total degree zero by duality, and the Serre and
orthogonality relations are homogeneous bracket identities.
The relations in the rank-two Cartan realization also have degree zero.
Consequently the presentation defines a grading
\[
M=\bigoplus_{j\in\Z}M^{[j]}.
\]
For $t\in\C^\times$, multiplication by $t^j$ on $M^{[j]}$ defines
an automorphism $\Phi(t)$, which acts on the generators as claimed.
It commutes with $H$. Moreover, $\sigma_M$ reverses the auxiliary
degree, so for $|t|=1$ it commutes with $\Phi(t)$.

The triangular decomposition $M=\mathfrak n^-\oplus\mathfrak h
\oplus\mathfrak n^+$ is homogeneous for this grading. All auxiliary
degrees in $\mathfrak n^+$ are nonnegative, and its degree-zero part
is generated by the positive simple generators of auxiliary degree
zero. A Lie monomial involving a generator from $U_m$ has strictly
positive auxiliary degree. Similarly, the degree-zero part of
$\mathfrak n^-$ is generated by the negative simple generators of
auxiliary degree zero. As the embedded algebra contains the Cartan
subalgebra and is generated by precisely these embedded simple root
spaces, this gives
\[
M^{[0]}=\widetilde\iota(M_g).
\]
For $\theta\in\R\setminus\pi\mathbb Q$, $t=e^{i\theta}$ is not a
root of unity, so $M^{\Phi(t)}=M^{[0]}$ because $M$ is an algebraic
direct sum. Taking $\sigma_M$-fixed points gives
\[
(M^{\sigma_M})^{\Phi(t)}=\widetilde\iota_\R(M_g^{\sigma_{M_g}}).
\]
\end{proof}

\section{Scope of the results}\label{sec:remarks}
Table~\ref{tab:summary} records which equivariant embeddings are
obtained for the normalized Fricke action. For non-Fricke $g$, any
real homomorphism between real forms of $M_g$ and $M$ complexifies
to a map covered by Theorem~\ref{thm:main_dichotomy}(2).

\begin{table}[!htb]
\centering
\caption{Embeddings into the Monster Lie algebra}\label{tab:summary}
\small
\renewcommand{\arraystretch}{1.22}
\setlength{\tabcolsep}{5pt}
\begin{tabularx}{\linewidth}{@{}>{\raggedright\arraybackslash}Xlll@{}}
\toprule
Class or family & Complex & Split real & Compact type\\
\midrule
$1A$ & Identity & Identity & Isomorphism\\
$2A$ & Proper & Proper & Proper\\
Fricke, $r>2$ (e.g.\ $3A,3C,4B$) & Proper & Obstructed & Proper\\
Non-Fricke (e.g.\ $2B$) & Zero maps only & Zero maps only & Zero maps only\\
\bottomrule
\end{tabularx}
\end{table}

The identification of a quantized Fricke algebra with the graded
Lie algebra $L_g$ of \cite{Car12} is supplied by
\cite[Proposition~4.1.1]{Car16}. An action specified independently
on a different model requires a comparison on the simple generators.
For $2A$ our construction uses the action of $2\cdot\B$ on the
twisted module, normalized on the ground line, and the real structure
in Proposition~\ref{prop:2A_real}. It does not identify the latter
with a separately prescribed real structure on BRST cohomology.

Two further questions concern the construction itself. Does a direct
map of physical states induce the Fricke embeddings without choosing
complements on the simple root spaces? For the superalgebras in
Section~\ref{sec:super}, which even subalgebras admit embeddings
in $M$? The argument for the full superalgebra uses odd generators
and does not answer this last question.

\section*{Note on AI use}
The author used Gemini~4~Neon and ChatGPT~6.2~Astra in exploring the
problem, drafting arguments and revising the exposition. ChatGPT
also assisted with proof review, source checks, correction of the
examples and preparation of this version. This is a working preprint
pending independent mathematical review.

\end{document}